\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}\newcommand{\Prb}{\mathbb P}
\newcommand{\norm}[1]{\left\|#1\right\|}
\title{Maximum and average independent sets at the Ramsey scale:\protect\\ spectral obstructions and vanishing-fugacity profiles}
\author{Yin Haining\\\small ORCID: \href{https://orcid.org/0009-0002-0767-5417}{0009-0002-0767-5417}}\date{4 January 2027 (preprint)}
\input{glyphtounicode}
\pdfglyphtounicode{A}{0041}
\pdfglyphtounicode{B}{0042}
\pdfglyphtounicode{C}{0043}
\pdfglyphtounicode{D}{0044}
\pdfglyphtounicode{Delta}{2206}
\pdfglyphtounicode{E}{0045}
\pdfglyphtounicode{F}{0046}
\pdfglyphtounicode{G}{0047}
\pdfglyphtounicode{H}{0048}
\pdfglyphtounicode{I}{0049}
\pdfglyphtounicode{J}{004A}
\pdfglyphtounicode{K}{004B}
\pdfglyphtounicode{L}{004C}
\pdfglyphtounicode{M}{004D}
\pdfglyphtounicode{N}{004E}
\pdfglyphtounicode{O}{004F}
\pdfglyphtounicode{Omega}{2126}
\pdfglyphtounicode{P}{0050}
\pdfglyphtounicode{Q}{0051}
\pdfglyphtounicode{R}{0052}
\pdfglyphtounicode{S}{0053}
\pdfglyphtounicode{T}{0054}
\pdfglyphtounicode{U}{0055}
\pdfglyphtounicode{V}{0056}
\pdfglyphtounicode{W}{0057}
\pdfglyphtounicode{X}{0058}
\pdfglyphtounicode{Z}{005A}
\pdfglyphtounicode{a}{0061}
\pdfglyphtounicode{alpha}{03B1}
\pdfglyphtounicode{arrowdown}{2193}
\pdfglyphtounicode{arrowright}{2192}
\pdfglyphtounicode{asteriskmath}{2217}
\pdfglyphtounicode{b}{0062}
\pdfglyphtounicode{bar}{007C}
\pdfglyphtounicode{bardbl}{2225}
\pdfglyphtounicode{braceleft}{007B}
\pdfglyphtounicode{braceleftbigg}{007B FE03}
\pdfglyphtounicode{braceright}{007D}
\pdfglyphtounicode{bracerightbigg}{007D FE03}
\pdfglyphtounicode{bracketleft}{005B}
\pdfglyphtounicode{bracketright}{005D}
\pdfglyphtounicode{c}{0063}
\pdfglyphtounicode{ceilingleft}{2308}
\pdfglyphtounicode{ceilingright}{2309}
\pdfglyphtounicode{colon}{003A}
\pdfglyphtounicode{comma}{002C}
\pdfglyphtounicode{d}{0064}
\pdfglyphtounicode{delta}{03B4}
\pdfglyphtounicode{e}{0065}
\pdfglyphtounicode{eight}{0038}
\pdfglyphtounicode{element}{2208}
\pdfglyphtounicode{emptyset}{2205}
\pdfglyphtounicode{endash}{2013}
\pdfglyphtounicode{epsilon}{03B5}
\pdfglyphtounicode{equal}{003D}
\pdfglyphtounicode{eta}{03B7}
\pdfglyphtounicode{f}{0066}
\pdfglyphtounicode{ff}{0066 0066}
\pdfglyphtounicode{ffi}{0066 0066 0069}
\pdfglyphtounicode{fi}{0066 0069}
\pdfglyphtounicode{five}{0035}
\pdfglyphtounicode{floorleft}{230A}
\pdfglyphtounicode{floorright}{230B}
\pdfglyphtounicode{four}{0034}
\pdfglyphtounicode{g}{0067}
\pdfglyphtounicode{gamma}{03B3}
\pdfglyphtounicode{greater}{003E}
\pdfglyphtounicode{greaterequal}{2265}
\pdfglyphtounicode{h}{0068}
\pdfglyphtounicode{hyphen}{002D}
\pdfglyphtounicode{i}{0069}
\pdfglyphtounicode{infinity}{221E}
\pdfglyphtounicode{intersection}{2229}
\pdfglyphtounicode{j}{006A}
\pdfglyphtounicode{k}{006B}
\pdfglyphtounicode{kappa}{03BA}
\pdfglyphtounicode{l}{006C}
\pdfglyphtounicode{lambda}{03BB}
\pdfglyphtounicode{less}{003C}
\pdfglyphtounicode{lessequal}{2264}
\pdfglyphtounicode{lscript}{2113}
\pdfglyphtounicode{m}{006D}
\pdfglyphtounicode{minus}{2212}
\pdfglyphtounicode{mu}{00B5}
\pdfglyphtounicode{n}{006E}
\pdfglyphtounicode{negationslash}{0338}
\pdfglyphtounicode{nine}{0039}
\pdfglyphtounicode{o}{006F}
\pdfglyphtounicode{omega}{03C9}
\pdfglyphtounicode{one}{0031}
\pdfglyphtounicode{p}{0070}
\pdfglyphtounicode{parenleft}{0028}
\pdfglyphtounicode{parenleftbig}{0028 FE01}
\pdfglyphtounicode{parenleftbigg}{0028 FE03}
\pdfglyphtounicode{parenright}{0029}
\pdfglyphtounicode{parenrightbig}{0029 FE01}
\pdfglyphtounicode{parenrightbigg}{0029 FE03}
\pdfglyphtounicode{period}{002E}
\pdfglyphtounicode{pi}{03C0}
\pdfglyphtounicode{plus}{002B}
\pdfglyphtounicode{prime}{2032}
\pdfglyphtounicode{propersubset}{2282}
\pdfglyphtounicode{q}{0071}
\pdfglyphtounicode{quoteright}{2019}
\pdfglyphtounicode{r}{0072}
\pdfglyphtounicode{radical}{221A}
\pdfglyphtounicode{s}{0073}
\pdfglyphtounicode{semicolon}{003B}
\pdfglyphtounicode{seven}{0037}
\pdfglyphtounicode{similar}{223C}
\pdfglyphtounicode{six}{0036}
\pdfglyphtounicode{slash}{002F}
\pdfglyphtounicode{square}{25A1}
\pdfglyphtounicode{summationdisplay}{2211 FE02}
\pdfglyphtounicode{summationtext}{2211 FE01}
\pdfglyphtounicode{t}{0074}
\pdfglyphtounicode{tau}{03C4}
\pdfglyphtounicode{three}{0033}
\pdfglyphtounicode{two}{0032}
\pdfglyphtounicode{u}{0075}
\pdfglyphtounicode{v}{0076}
\pdfglyphtounicode{w}{0077}
\pdfglyphtounicode{x}{0078}
\pdfglyphtounicode{y}{0079}
\pdfglyphtounicode{z}{007A}
\pdfglyphtounicode{zero}{0030}
\pdfglyphtounicode{zeta}{03B6}
\hypersetup{pdfauthor={Yin Haining}}
\begin{document}\maketitle
\begin{abstract}
We construct maximal triangle-free graphs at the scale $s_N=\sqrt{N\ln N}$ with minimum, average and maximum degrees asymptotic to $s_N$, and adjacency error $o(s_N)$ from the constant rank-one matrix. Nevertheless their independence number divided by the mean size of a uniformly chosen independent set stays a fixed amount below two. The construction distributes a dense occupancy gadget among slowly many smaller pieces, saturates them jointly, and connects them to actual HHKP cores through total-dominating root pools. We also obtain the exact leading hard-core pressure and occupancy profile of suitably chosen actual cores, and transfer it to the graft for every vanishing fugacity sequence. In particular the obstruction at fugacity one does not extend to vanishing fugacity. This manuscript upgrades the earlier saturated-graft note; it gives no improvement to the Ramsey asymptotic constant.
\end{abstract}
\section{Statements and relationship to previous results}
For a finite graph $G$ let $\alpha(G)$ be its independence number,
\[
 Z_G(\lambda)=\sum_{I\text{ independent}}\lambda^{|I|},\qquad
 \mu_G(\lambda)=\frac{\sum_I|I|\lambda^{|I|}}{Z_G(\lambda)}.
\]
At $\lambda=1$ this is uniform sampling from all independent sets. A graph is maximal triangle-free when every nonedge has a common neighbor. Set $s_n=\sqrt{n\ln n}$.

\begin{theorem}\label{thm:gap}
For every $\eta>0$, let $c=\min(\eta/8,1/8)$. There is a sequence of maximal triangle-free graphs $G_N$ with
\[
 \delta(G_N)\sim d_{\rm av}(G_N)\sim\Delta(G_N)\sim s_N,
 \qquad \norm{A_{G_N}-(s_N/N)J_N}=o(s_N),
\]
and
\[
 \alpha(G_N)=(1+4c+o(1))s_N\le(1+\eta)s_N,\qquad
 \mu_{G_N}(1)\ge(1/2+13c/6-o(1))s_N.
\]
In particular
\[
 \limsup\frac{\alpha(G_N)}{\mu_{G_N}(1)}
 \le2-\frac{2c}{3+13c}<2.
\]
\end{theorem}

\begin{theorem}\label{thm:profile}
The underlying actual HHKP cores $H_0$ and their maximal triangle-free saturations $H$, on $n$ vertices, may be chosen with all degrees asymptotic to $s_n$ and $\alpha\sim s_n$ so that, for either $L=H_0,H$ and every $0<\lambda_n\le1$ with
$\ln(1/\lambda_n)/\ln n\to a\in[0,\infty)$,
\[
 \frac{\ln Z_L(\lambda_n)}{s_n\ln n}\longrightarrow
 \frac12(1/2-a)_+^2,\qquad
 \frac{\mu_L(\lambda_n)}{s_n}\longrightarrow(1/2-a)_+.
\]
The same limits hold for the grafts of Theorem \ref{thm:gap} for every such sequence with $\lambda_N\to0$. For $a=+\infty$ both limits are zero. In particular subpolynomial vanishing fugacity gives
$\alpha(G_N)/\mu_{G_N}(\lambda_N)\to2+8c$.
\end{theorem}

The maximum-to-average question and occupancy bounds of Davies--Jenssen--Perkins--Roberts \cite{DJPR} are the starting point. Dense product-gadget counterexamples, including the $C_5$ construction used here, have precedents \cite[Appendix C.3]{ZZATW}. We claim neither that gadget nor the first counterexample to a general ratio-two conjecture. The HHKP construction \cite{HHKP} provides the critical sparse core; its random overlay, triangle deletions and exposure estimates are imported and explicitly retained. Our purpose is to combine saturation, uniform degree and a vanishing relative spectral error with a fixed occupancy gap, and then describe exactly what vanishing fugacity does on these graphs. The earlier saturated-graft draft is an earlier version of this paper, not a separate claimed contribution. The three-layer deletion construction belongs to a different route and is not included.

\section{The actual core and the exposure estimate}
We use the two-color HHKP construction with fiber scale $\ln^2n$, base size $m_0\sim n/\ln^2n$ and edge probability $p=s_n/(2n)$. Vertex labels have a uniformly injective map into the product of the two base vertex sets. Retain the prescribed HHKP triangle deletions and coalescence of repeated edges to obtain $H_0$. Its good event is the intersection of their degree, medium-center and small-center controls. All estimates below concern this actual deleted graph.

The inherited degree estimates give $d_{H_0}(v)=(1+o(1))s_n$ uniformly, while the HHKP independence estimate gives $\alpha(H_0)\sim s_n$. Saturate internally to $H$ by adding edges without creating triangles. Since every neighborhood in a triangle-free graph is independent, $d_H(v)\le\alpha(H_0)$, so the added degree is $o(s_n)$ uniformly. Hence all degrees of $H$ remain asymptotic to $s_n$ and $\alpha(H)\sim s_n$.

\begin{lemma}[Prescribed allowed pairs]\label{lem:exposure}
Fix $k=\lceil(1+\varepsilon)s_n\rceil$, $0<\varepsilon\le1/2$. For a fixed vertex set $U$ and its fixed projection, let $\ell_R,\ell_B$ be its two projection sizes. Prescribe a set of $A$ allowed colored base pairs using only that projection and a specified partition of $U$, before seeing the random edges. Write
\begin{align*}
 f={}&\binom{\ell_R}2+\binom{\ell_B}2\\
 &-\sum_{i=R,B}\min\left\{\binom{k-\ell_i}2,
 \binom{pn}2+\binom{k-\ell_i-pn}2\right\}.
\end{align*}
For arbitrarily small fixed $\zeta>0$, the HHKP cutoffs can be chosen so that
\[
 \Prb(\text{all forbidden pairs absent in }H_0,\ \mathcal R\mid\pi)
 \le\min\{1,\exp[-p(f-A-\zeta s_n^2)]\}.
\]
Also the projection probability is at most
\[
 \exp[-(2k-\ell_R-\ell_B)\ln n/2+o(s_n\ln n)]
\]
uniformly in the projection sizes.
\end{lemma}
\begin{proof}
Follow HHKP's initial exposure of exterior centers, heavy fibers and their large projected neighborhoods. On good completions this leaves at least $f-O(\varepsilon_1k^2)$ actual open colored pairs. Expose the prescribed allowed pairs as well; this removes at most $A$ tests. Remaining Bernoulli edges are independent conditional on the exposure history, not conditional on the final good event.

In the subsequent lexicographic exposure, whether a tested pair is already closed in its own color is determined by earlier tests. Let $T_R,T_B$ be the remaining tests not already so closed, and let $u_R,u_B$ be their successful edges. On the forbidden-pair event each success must be closed by the opposite color. If $u_R\ge u_B$, expose blue first. Its successes have at most $\binom{k^2}{u_B}$ choices of ordinal test positions. On a good completion the eligible red successes lie among at most $3\varepsilon_1k^2$ opposite-color closure candidates, by the medium/small-center bounds, because the huge centers were exposed initially. Their choices are at most $\binom{3\varepsilon_1k^2}{u_R}$.

For a fixed encoding, force every $T$-test to succeed or fail according to its encoded positions, and sample only the non-$T$ tests normally. The test status is known at encounter; after blue exposure the red candidate ranks are known. Thus this is a nonanticipating process. Accepted transcripts have original probability bounded by its total probability (at most one) times
$p^{u_R+u_B}(1-p)^{|T_R|+|T_B|-u_R-u_B}$.
On accepted paths the final lower bound on $|T_R|+|T_B|$ is valid. Summing the binomial factors as in HHKP gives
$\exp[-p(f-A-O(\sqrt{\varepsilon_1}k^2))]$.
The other order treats $u_B\ge u_R$. Small enough fixed cutoffs absorb the errors into $\zeta s_n^2$. This transcript argument does not assert independence of the surviving edges. Finally rectangle counting of the injective projection gives the stated entropy bound, with error $O(s_n\ln\ln n)$.
\end{proof}

\section{Root pools and mixed independence}
Fix a large integer $K$; all probabilistic limits in this section are first for fixed $K$. Let $3K\le g\le5K$ and choose disjoint uniform initial root pools $R_j^0$, each of size $q\le s_n$. Suppose $q/s_n=1-c/K+o(1)$. Remove from consideration root labels sharing either projection coordinate with another root. Their expected number is $O(K^2\ln^3n)=o(s_n)$; along the final diagonal it is at most $s_n/K$. The graph retains the corresponding connector vertices; only the proofs discard them.

\begin{lemma}\label{lem:pools}
With probability tending to one, the good root labels have no independent subset of size $\lceil s_n/K\rceil$ and no two disjoint anticomplete subsets of that size. Further, there is no mixed pattern consisting of an independent core set $I$ and root subsets $S_j\subset R_j^0$, with all of $I,S_1,\ldots,S_g$ pairwise disjoint, with $I$ anticomplete to all $S_j$ and distinct $S_i,S_j$ anticomplete, whose total size is $\lceil(1+1/K)s_n\rceil$.
\end{lemma}
\begin{proof}
For the first two assertions extend any putative root pattern to a $k$-set of good roots and allow every base pair except the required forbidden ones. Both projections are injective. Lemma \ref{lem:exposure} gives probability $\exp[-\Omega_K(s_n\ln n)]$; there are only $\exp(O_K(s_n))$ choices within the pools.

For the mixed assertion put $a=|I|/s_n$, $b'=\sum|S_j|/s_n$, $\kappa=k/s_n$ and $\tau=(\ell_R+\ell_B-k)/s_n$. Allow only pairs inside individual $S_j$. Then $A\le(q-1)\sum|S_j|\le b's_n^2$. The number of choices is at most
$\exp[(a/2)s_n\ln n+o(s_n\ln n)]$.
Combining projection entropy with Lemma \ref{lem:exposure}, the exponent divided by $s_n\ln n$ is at most the smaller of
\[
 (\tau-b')/2+o(1),\qquad
 -\varepsilon\tau/2+\zeta/2+o(1),\quad \varepsilon=1/K.
\]
Here $f\ge(k-1)(\ell_R+\ell_B-k)=\kappa\tau s_n^2+o(s_n^2)$ was used. If $\tau\le-\varepsilon/8$ the first bound is negative; if $\tau\ge\varepsilon/8$ the second is negative for small $\zeta$. In the middle range, some $k-\ell_i$ exceeds $pn$ by at least $7\varepsilon s_n/16+o(s_n)$. The split term in $f$ then improves its lower bound by at least $\varepsilon s_n^2/8$. This makes the exponent strictly negative there as well. The union bound completes the proof, even without projection injectivity for the mixed pattern.
\end{proof}

Each pool can be repaired to totally dominate $H_0$. Conditional on the core, the probability a vertex is missed is at most
$\exp[-q\delta(H_0)/n]=n^{-1+c/K+o(1)}$.
Over all $g$ pools the expected number missed is $O_K(n^{c/K+o(1)})=o(s_n)$. Add one actual neighbor for each miss. There are at most $s_n/K$ added root copies on the chosen diagonal. Uniform hypergeometric bounds give $O_K(\ln n)$ original roots in each core neighborhood; the saturated added degree and repairs are $o(s_n)$. Thus every vertex sees $o(s_n)$ total root copies.

\section{Many small gadgets with joint saturation}
Let $m$ be the nearest even integer to $cs_n/K$, and put $M=Km\sim cs_n$. Begin with $K$ disjoint copies of $C_5\square K_{m,m}$, with $10K$ layers of size $m$. Their independence number is $4M$ and their degrees are $m+2$.

To saturate jointly, use a family $\mathcal Q$ of independent sets of size $m$. Include every full layer. For a pair of layers joined by a matching, complementary balanced binary labels of the $m$ vertices give two opposite half-layer choices for each bit; every unmatched pair is separated by a bit. For a layer pair with no edges, include all four half-layer choices of a fixed balanced bit. Complete bipartite layer pairs need no sets. Thus every original nonedge is contained in some $Q\in\mathcal Q$, and
$|\mathcal Q|=O(K^2+K\log m)$.
For each $Q$ add hubs $A_Q,B_Q$, both adjacent to $Q$, with $A_QB_R$ present exactly when $Q\cap R=\varnothing$; there are no same-side hub edges.

This graph $C^*$ is triangle-free. Original nonedges have a common added hub. An original-hub nonedge is covered by a complementary partial set or an unused full layer; nonadjacent opposite hubs share an original vertex; same-side hubs share an opposite hub on an unused full layer. This verifies maximality without arbitrary later additions. There are $H_{\rm loc}=O(K^2+K\log m)$ local hubs, and each degree is $m+O(H_{\rm loc})$. Along the slow diagonal $H_{\rm loc}=o(m)$. The graph has a proper five-coloring: three reused colors on the original products and two on the hub sides.

\begin{lemma}\label{lem:gadgetmean}
For each fixed $\delta>0$, a uniform independent set of the jointly saturated $C^*$ has size at least $(13/6-\delta)M$ except with probability $\exp[-\Omega_\delta(M)+O(K)+O(H_{\rm loc})]$.
\end{lemma}
\begin{proof}
For one product gadget enumerate the 32 partitions of its five cycle labels between the left and right supports. The corresponding independent choices factor over the $m$ fibers. Ten partitions have maximum product 24 and mean size $13m/6$; every other product is at most 16. For $K$ copies, if at least $\gamma K$ partitions are nondominant their total weight loses a factor $(16/24)^{\gamma M}$. Otherwise the dominant fiber variables, all in $[0,2]$, have mean at least $(13/6)(1-\gamma)M$, and Hoeffding gives an exponential lower tail. Choose $\gamma$ small in terms of $\delta$ and sum over $32^K$ assignments. One dominant assignment already gives at least $24^M$ independent sets. Multiple membership in assignments only enlarges the upper bound. Projecting independent sets of $C^*$ to the original products has multiplicity at most $2^{H_{\rm loc}}$ and every original independent set has an extension with no hubs. This proves the claim. Crucially the exponent is of order $M$, not $m$, even as $K$ grows.
\end{proof}

\section{The saturated graft and its occupancy}
Split each of the five colors of $C^*$ into up to $K$ nonempty almost equal independent groups $J_j$. Then $g=O(K)$ and $\max|J_j|=o(s_n)$. For each repaired root $z\in R_j$, add a connector $(z,j)$ adjacent to $N_H(z)$ and all of $J_j$. Two connectors $(z,i),(w,j)$ are adjacent exactly when $i\ne j$ and $zw\in E(H)$. There are no direct $H$--$C^*$ edges.

The graft is triangle-free: connector neighborhoods within either original part are independent; adjacent connectors have different $J$ groups and roots with no common core neighbor; three pairwise adjacent connectors would yield a triangle among the roots. It is maximal. Core--gadget pairs are covered by total domination of $R_j$; core--connector nonedges are covered by saturation of $H$ (or a neighbor of the identical root); gadget--connector nonedges use a connector in the gadget vertex's group whose root neighbors the first root. Same-group connectors share $J_j$, while different-group nonadjacent connectors share a core neighbor. Internal nonedges are already covered.

All degrees are $s_n+o(s_n)$. Core and connector vertices gain only $o(s_n)$ root-neighborhood degree. A gadget vertex has degree
$m+o(m)+|R_j|=s_n+o(s_n)$ because $q=\lfloor s_n-m\rfloor$. The total new vertices number $O(Ks_n)$, so $N\sim n$ on a slow diagonal with $Ks_n/n\to0$.

Lemma \ref{lem:pools}, after discarding bad, repaired, or duplicated roots at cost $O(s_n/K)$, bounds the core-plus-connector part of every independent set by $(1+o(1))s_n$. The gadget contributes at most $4M+O(H_{\rm loc})$. Conversely independent sets of $H$ and $C^*$ can be combined without connectors. Hence
$\alpha(G)=(1+4c+o(1))s_n$.

The same anticomplete-pool property implies that any independent connector set is concentrated in one group after deleting $u=O(s_n/K)$ connectors. Indeed if the vertices outside a largest group total at least three times $s_n/K$, divide their occupied groups into two collections each containing at least $s_n/K$ roots, contradicting Lemma \ref{lem:pools}. This gives a deterministic deletion map into the union of families using just one connector group, with at most
\[
 \sum_{j\le u}\binom{O(Ks_n)}j
 =\exp[O((s_n/K)\ln K)+o(s_n)]=\exp(o(s_n))
\]
preimages per image.

Within the family using group $j$, condition first on the gadget independent set. The remaining core-plus-connectors is the uniform hard-core model on either $H$ or $H$ with that one group, both triangle-free on $n+O(s_n)$ vertices and maximum degree $(1+o(1))s_n$. The DJPR occupancy bound at $1/\ln n$ and monotonicity give $\mu_{1/2}\ge(1/2-o(1))s_n$. Integrating $\mu_t/t$ from $1/2$ to 1 and applying Markov to $2^{-|I|}$ yields an exponential lower tail below $(1/2-\delta)s_n$.
Instead condition on the core and connectors. The gadget is uniform on $C^*$ or $C^*-J_j$. Deleting $J_j$ distorts probabilities by at most $2^{|J_j|}=\exp(o(s_n))$. Lemma \ref{lem:gadgetmean} therefore gives an exponential lower tail below $(13c/6-\delta)s_n$. Combining the conditional estimates, taking the union over groups, and multiplying by the deletion-map preimage bound proves the occupancy lower bound of Theorem \ref{thm:gap}.

\section{The spectral estimate}
The actual HHKP core has
\begin{equation}\label{eq:spectralcore}
 A_H=(s_n/n)J_n+E_n,\qquad\norm{E_n}=o(s_n).
\end{equation}
Here is the relevant derivation. Matrix Bernstein on each independent base adjacency matrix, followed by the incidence lift through the fibers, gives a centered norm at most
$O(\sqrt{s_n}(\ln n)^{3/2}+(\ln n)^3)=o(s_n)$.
The conditional mean of each lift is its constant rank-one term up to the missing same-coordinate blocks, whose norm is $O(s_n(\ln n)^2/n)$. The red and blue contributions give the coefficient $s_n/n$. Actual double-edge coalescence and triangle deletions have maximum row sum $o(s_n)$ by the uniform actual-degree/deletion estimates; their operator norm is therefore $o(s_n)$. Saturation also changes maximum row sum by $o(s_n)$. This proves \eqref{eq:spectralcore} for the actual graph, not only for the undeleted overlay.

Order the graft by core, gadget and connectors. The core-to-connector rectangular block has maximum core row $o(s_n)$ and maximum connector row $O(s_n)$, so its norm is $o(s_n)$ by the geometric-mean row bound. The gadget-to-connector block has maximum row $O(s_n)$ on the gadget side and $o(s_n)$ on the connector side. The connector induced graph has maximum degree $o(s_n)$. Finally the internal gadget degree is $m+O(H_{\rm loc})=o(s_n)$; distributing the gadgets is what removes the fixed-size localized spectral block.
Consequently $A_G$ differs by $o(s_n)$ from the embedded $(s_n/n)J_n$. Since $N\sim n$, the normalized indicator of the core and the global normalized constant vector differ by $o(1)$, and $s_N\sim s_n$. This proves the spectral part of Theorem \ref{thm:gap}. It specifies adjacency operator-norm pseudorandomness, not every possible notion of pseudorandomness.

\section{Counting actual independent sets below the critical size}
Let $i_k(H_0)$ count independent $k$-sets. For each fixed $0<t\le1$, $k=\lfloor ts_n\rfloor$, the HHKP exposure estimates may be used before their final $k>(1+\varepsilon)s_n$ exclusion step. A weaker open-pair count suffices:
\[
 f_0=\binom{\ell_R}2+\binom{\ell_B}2
 -\binom{k-\ell_R}2-\binom{k-\ell_B}2
 =(k-1)(\ell_R+\ell_B-k).
\]
The medium, small and huge center bounds remain valid for fixed positive $t$: their cutoffs are separated by powers of $n$, their lost pairs are $o(k^2)$, and the projection-fiber entropy is still $O(s_n\ln\ln n)$. In the huge-center bound use the total projection size $k-\ell_i+o(k)$ and drop the sharper split improvement, giving $f_0$. The same transcript proof yields
\[
 \Prb(I\text{ independent},\mathcal R\mid\pi)
 \le\min\{1,e^{-p(f_0-\zeta s_n^2)}\}.
\]
This extension uses the actual HHKP deletion/exposure structure; the companion technical proof records the cutoff checks separately.

Multiply by projection entropy and the number of $k$-sets, and put $\tau=(\ell_R+\ell_B-k)/s_n\le t+o(1)$. If $\tau<0$ use probability at most one; otherwise the exponent is at most $(1-t)\tau/2+\zeta/2+o(1)$. Thus
\[
 \E[i_k(H_0)1_{\mathcal R}]
 \le\exp[(t(1-t)/2+\zeta/2+o(1))s_n\ln n].
\]
Markov proves the corresponding upper bound with arbitrarily small fixed slack. At stage $K$ impose it for the finite mesh $t=j/K$, together with all earlier graph, root and spectral events. Choose a sufficiently large deterministic $n_K$ where all hold. Between mesh points use
$i_k\le i_\ell n^{k-\ell}$ for the nearest lower mesh $\ell$. With $i_0=1$ and the inherited $\alpha\le(1+o(1))s_n$, this gives uniformly in all allowable $k$ on the diagonal
\begin{equation}\label{eq:counts}
 i_k(H_0)\le\exp[(f(k/s_n)+o(1))s_n\ln n],
 \qquad f(t)=t(1-t)/2.
\end{equation}
Saturation can only decrease these counts, so the same holds for $H$. No probabilistic uniformity as $t\downarrow0$ is assumed.

\section{Pressure, concentration, and pointwise vanishing transfer}
Put $a_n=\ln(1/\lambda_n)/\ln n\to a$. Weighting \eqref{eq:counts} by $\lambda_n^k$ gives the upper pressure bound from the unique maximum of
$f(t)-at$ on $[0,1]$, attained at $t_a=(1/2-a)_+$ with value $t_a^2/2$.
DJPR's partition-function bound \cite[Theorem 4]{DJPR} for a triangle-free graph of maximum degree $d$ is
\[
 \ln Z_L(\lambda)\ge\frac n{2d}
 \{W(d\ln(1+\lambda))^2+2W(d\ln(1+\lambda))\}.
\]
For $d\sim s_n$ and $a<1/2$, the Lambert function divided by $\ln n$ tends to $1/2-a$; also $n/d\sim s_n/\ln n$. This gives the matching lower bound. For $a\ge1/2$, $Z\ge1$ suffices. Strict concavity and \eqref{eq:counts} give
\[
 \Prb_L\{|\,|I|/s_n-t_a|>\delta\}
 \le\exp[-\Omega_\delta(s_n\ln n)]
\]
for each fixed $\delta>0$. Since $|I|=O(s_n)$, the means converge as well. This avoids differentiating a pressure limit at the endpoint $a=0$.

For the graft write its parts as $H,C^*,B$. The minority-deletion argument works with weights for $0<\lambda\le1$: its multiplicative cost is
$W_{\rm del}=\sum_{j\le u}\binom{|B|}j\lambda^j\le\exp(o(s_n))$.
If $b$ is the largest connector-group size, then
\[
 Z_H\le Z_G\le gW_{\rm del}(1+\lambda)^{|C^*|+b}Z_H.
\]
The same upper inequality holds with both sides restricted to any event depending only on the original core set. Its logarithmic factor is $O(s_n)$, negligible against $s_n\ln n$, so it transfers pressure and core concentration.

If $\lambda\to0$, the gadget contributes $o(s_n)$ to the mean because each vertex has occupation probability at most $\lambda/(1+\lambda)$ and $|C^*|=O(s_n)$. To control all $O(Ks_n)$ connectors, if at least $\delta s_n$ are occupied the deletion image retains at least $\delta s_n/2$ in one group. Ignoring other constraints gives
\[
 \Prb_G\{|I\cap B|\ge\delta s_n\}
 \le gW_{\rm del}(1+\lambda)^{|C^*|}2^b
 \lambda^{\delta s_n/2}
 =\exp[-\omega(s_n)].
\]
Together with $|I|\le\alpha(G)=O(s_n)$ this gives connector mean $o(s_n)$. No condition $K\lambda\to0$ is needed. The full graft therefore has the asserted occupancy profile for every vanishing sequence. For $a=+\infty$ use $\mu_G\le N\lambda/(1+\lambda)$ and $\ln Z_G\le N\ln(1+\lambda)$.
The exponentially stronger $s_n\ln n$ tail belongs to the core; the above extra-occupancy argument only supplies $\exp[-\omega(s_n)]$ for the graft.

\section{Diagonal, scope, and proof records}
At each fixed $K$ there are finitely many required probability-one-asymptotic events. Choose $n_K$ large enough also that $H_{\rm loc}/m\to0$, $Ks_n/n\to0$, root repairs and collisions are at most $s_n/K$, and all displayed errors vanish. This defines one graph sequence independent of the later fugacity choice. The conclusions hold for every subsequently chosen sequence of fugacities, including choices depending on the realized graphs.

The public supplementary proof excerpts are in the source archive as separately labelled listings in \texttt{reproduction.tex}. Run \texttt{python anc/extract.py} to restore and hash-check them. In the extracted \texttt{notes} directory, \texttt{r5-actual-degree.txt}, Section 1, supplies the actual all-degree/deletion calculation; \texttt{r10-allowed-pairs-graft.txt}, Section 1 and the final transcript subsection, gives the allowed-pair exposure argument; \texttt{r15-core-profile.txt}, Sections 1--2, gives the fixed-positive-$t$ extension and finite-mesh diagonal. The R9, R12, R13 and R14 excerpts supply the local saturation, core spectrum, many-gadget construction and pressure transfer, respectively. HHKP and DJPR remain cited external inputs. The $C_5$ support-partition enumeration can be checked exactly and separately; it does not validate the probabilistic asymptotics. The HHKP construction and DJPR inequalities remain cited external inputs. The fixed ratio gap disappears as $c\downarrow0$, and the construction does not reach an independence constant below the known critical scale. The fixed-$\lambda=1$ obstruction says nothing adverse about every adaptive strategy: Theorem \ref{thm:profile} explicitly gives a different limit for vanishing fugacity.

\section*{AI disclosure and license}
AI tools were used for mathematical development, drafting, literature
comparison and review of fixed manuscripts. OpenAI Codex assisted with
preparation and checking of this submission. The text was primarily
AI-generated. The author reports that the contribution has not yet been
personally checked and understood. AI-assisted reviews and finite checks
are not human peer review or full Lean formalization.
This article and its accompanying scholarly material are distributed under
\href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0}.
\end{document}